\pdfoutput=1
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{needspace}
\usepackage[section]{placeins}
\let\origsection\section\renewcommand\section{\Needspace{8\baselineskip}\origsection}
\let\origsubsection\subsection\renewcommand\subsection{\Needspace{6\baselineskip}\origsubsection}
\let\origparagraph\paragraph\renewcommand\paragraph{\Needspace{5\baselineskip}\origparagraph}
\AddToHook{env/theorem/before}{\Needspace{3\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{6\baselineskip}}
\AddToHook{env/theoremA/before}{\Needspace{6\baselineskip}}
\AddToHook{env/remark/before}{\Needspace{4\baselineskip}}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{.6\linespacing\@plus.4\linespacing}{-.5em}{\normalfont\bfseries}}
\providecommand\@wraptoccontribs[2]{}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{theoremA}{Theorem A}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\eps}{\varepsilon}
\renewcommand{\Re}{\operatorname{Re}}

\title[Turán's pure power sum problem]{Turán's pure power sum problem:\\ certified bounds for finite $n$ and $\limsup R_n\le 0.68637$}
\author{Vasileios Bakeas}
\address{Department of Mechanical Engineering, University of Thessaly, Volos, Greece}
\email{\href{mailto:bakeasb@gmail.com}{bakeasb@gmail.com}}
\urladdr{\url{https://orcid.org/0009-0002-9714-9372}}
\contrib[with an appendix by]{Ricardo Pinho}
\address[Ricardo Pinho]{}
\urladdr{\url{https://orcid.org/0009-0006-2744-2599}}
\date{November 2026}
\keywords{Turán's pure power sum problem, power sums, Erdős problem \#519, Volterra integral equation, interval arithmetic, computer-assisted proof}

\begin{document}

\begin{abstract}
For $n\ge1$ let $R_n=\inf\max_{1\le k\le n}|z_1^k+\dots+z_n^k|$, the infimum being over all complex $z_1=1,z_2,\dots,z_n$. This is Turán's pure power sum problem (Erdős problem \#519). The best published upper bound for the constant $\limsup R_n$ is $0.69368$, from a computation of Harcos reported by Biró in 2000. We prove $\limsup_{n\to\infty}R_n\le0.68637$. The construction is the Biró--Harcos linearization, with the first half of the power sums prescribed as $s_k=Te^{i\varphi(k/n)}$ for a piecewise-linear phase $\varphi$ that varies from the start. We prove a limit theorem: the quantity that controls the second half converges to an explicit functional of the solution of a linear Volterra equation whose associated operator is a contraction. The resulting inequality is certified in ball arithmetic by an a posteriori error bound, with two separately written programs that follow the same mathematical argument. We also give rigorous upper bounds for $R_n$ at 13 values of $n$ between $300$ and $10^6$, from explicit exact certificates, each checked by one or two programs written independently of the generator. In an appendix, R.~Pinho applies the limit theorem to a finer profile, with sharper error bounds, and certifies $\limsup R_n\le0.6863607950$. The work was done with substantial help from AI models; it has not been refereed.
\end{abstract}

\maketitle

\section{Introduction}

For complex numbers $z_1,\dots,z_n$ write $s_k(z)=z_1^k+\dots+z_n^k$, and put
\[
R_n=\inf_{z_1=1,\ z_2,\dots,z_n\in\C}\ \max_{1\le k\le n}|s_k(z)| .
\]
Turán asked how small all of the first $n$ power sums can be when one of the numbers is $1$; see his book \cite{Tur84}. The question appears as Erdős problem \#519 \cite{EP519}, and the constant $\limsup R_n$ is entry C42 of the Optimization Constants repository \cite{TaoOC}. Many authors normalize by $1=z_1\ge|z_2|\ge\dots\ge|z_n|$. This gives the same $R_n$ (Lemma~\ref{lem:norm}).

\paragraph{Known bounds.} Atkinson proved $R_n>1/6$ \cite{Atk61}; see also \cite{Atk69}. Biró improved this to $R_n>1/2$ \cite{Bir94}, and then to $R_n>q$ for an absolute constant $q>1/2$ \cite{Bir00b}. In the other direction, it is trivial that $R_n<1$, and Komlós, Sárközy and Szemerédi \cite{KSS64} proved $R_n<1-1/(250n)$ for large $n$. The breakthrough is due to Biró \cite{Bir00}, who proved for the first time that $\limsup R_n<1$, and showed that $R_n<5/6$ for all large $n$. His linearization technique is the basis of the present paper. In the same paper he reports a computation of Harcos, based on his construction, which gives $\limsup R_n<0.69368$. Harcos \cite{Har} also rewrote Biró's proof in a more concise form, starting from the inverse Newton--Girard formulae, and this form is our starting point. Cheer and Goldston \cite{CG96} computed near-optimal configurations for $n\le55$, and their values decrease with $n$.

In 2026 a sequence of unrefereed contributions to \cite{TaoOC}, most of them prepared with AI assistance, lowered the claimed value of $\limsup R_n$ to $0.6906538$ (Griego \cite{Gri26}), then, through refined step profiles of Röhrig and Plata, to $0.6888863712$ (Pinho \cite{Pin26}) and $0.6873358063$ (Koshta \cite{Kos26}). These use a coefficient-cancellation construction in which the phase of the prescribed power sums is constant on a first block of length $\tau n$.

\paragraph{Results.} Our main result is the following.

\begin{theorem}\label{thm:main}
$\displaystyle\limsup_{n\to\infty}R_n\le0.68637$.
\end{theorem}

\Needspace{6\baselineskip}
The proof has three parts.
\begin{enumerate}
\item The Biró--Harcos linearization (Lemma~\ref{lem:harcos}): if the first $K\ge\lfloor n/2\rfloor$ power sums are prescribed, the remaining ones can be chosen with one common modulus $F_n$ so that $1$ is among the $z_j$. Hence $R_n\le\max(T,F_n)$, where $T$ bounds the prescribed moduli.
\item A limit theorem (Theorem~A, Section~\ref{sec:limit}). We prescribe $s_k=Te^{i\varphi(k/n)}$ for $k\le\lfloor n/2\rfloor$, where $\varphi$ is any piecewise-linear function on $[0,\frac12]$. Then $F_n\to F$, and $F$ is an explicit functional of the bounded solution of a linear Volterra equation. The analytic inputs are that the integral operator of this equation is a contraction and that $\Re\gamma\ge0$, where $\gamma=Te^{i\varphi(0)}$. For a constant phase, Theorem~A reduces to the formula behind the bound $0.69368$ of Biró and Harcos.
\item A certified inequality (Section~\ref{sec:cert}). For an explicit profile with $T=0.68637$ we show $F<T$. We use an a posteriori bound for the Volterra equation and ball arithmetic (Arb \cite{Joh17}), and two separately written programs give $F\le0.6863660$ and $F\le0.6863615$ (Section~\ref{sec:discussion} explains what this does and does not guarantee).
\end{enumerate}
Compared with the 2026 certificates, the phase varies from the start (``first-block cut-off $\tau=0$''), and the correction terms of those works are replaced by the Volterra equation.

We also give rigorous upper bounds for $R_n$ at specific $n$ (Theorem~\ref{thm:finite} and Table~\ref{tab:finite}). For example $R_{1\,000\,000}\le0.686368028005$. Each bound comes from one explicit $n$-tuple, stored as an exact certificate, and every $|s_k|$, $1\le k\le n$, is checked by at least two programs. As far as we could find, no rigorous bounds for specific $n>55$ were known before.

\paragraph{Subsequent work.} After a first version of this work was made public (with the bound $0.6865$), R.~Pinho used Theorem~A with $49$ phases on the non-uniform knots $j^2/4608$, together with sharper bounds for the propagation of the residual, to certify $\limsup R_n\le0.6863607950$ \cite{Pin26b}. His proof is given in Appendix~\ref{app:pinho}. We checked his derivation and ran his main verifier on smaller grids; an independent floating-point solution of the limit equation for his profile gives $F\approx0.686360744$, consistent with his certified bounds (Section~\ref{sec:discussion}).

\begin{table}[ht]
\centering
\caption{Upper bounds for $\limsup R_n$, in chronological order. The unrefereed entries are listed in, or have been submitted to, \cite{TaoOC}.}\label{tab:history}
\medskip
\begin{tabular}{lll}
\toprule
upper bound for $\limsup R_n$ & source & status\\
\midrule
$5/6$ & Biró \cite{Bir00} & refereed\\
$0.69368$ & Biró's construction, computation of Harcos \cite{Bir00} & refereed\\
$0.6906538$ & Griego \cite{Gri26} & unrefereed\\
$0.6888863712$ & Pinho \cite{Pin26} & unrefereed\\
$0.6873358063$ & Koshta \cite{Kos26} & unrefereed\\
$0.68637$ & this paper (Theorem~\ref{thm:main}) & unrefereed\\
$0.6863607950$ & Pinho, Appendix~\ref{app:pinho}, using Theorem~A & unrefereed\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:history} summarizes the known upper bounds.

\paragraph{Organization.} Section~2 contains the normalization and the Biró--Harcos linearization. Section~3 states and proves the limit theorem (Theorem~A). Section~4 contains the a posteriori bound, the certified computation and the proof of Theorem~\ref{thm:main}. Section~5 gives the bounds for finite $n$, and Section~6 discusses the results and some open questions. Appendix~\ref{app:profile} lists the profile, and Appendix~\ref{app:pinho}, by R.~Pinho, gives the certificate for $0.6863607950$.

\paragraph{Status.} The proofs are complete and the computations can be repeated from the published certificates \cite{Bak26,Bak26b}. The work was carried out with substantial help from AI models (see the statement at the end). It has not been refereed, and no professional mathematician has checked it yet.

\section{Normalization and the Biró--Harcos linearization}

\begin{lemma}\label{lem:norm}
Let $R_n'$ be the infimum of $\max_{k\le n}|s_k(z)|$ over all $z\in\C^n$ with $\max_j|z_j|=1$. Then $R_n'=R_n$.
\end{lemma}

\begin{proof}
If $\max_j|z_j|=|z_{j_0}|=1$, put $w_j=z_j/z_{j_0}$. Then $w_{j_0}=1$ and $|s_k(w)|=|s_k(z)|$; since the power sums are symmetric, we may renumber so that $w_1=1$. So $R_n\le R_n'$. Conversely, if $z_1=1$, let $\lambda=\max_j|z_j|=|z_{j_0}|\ge1$ and put $w_j=z_j/z_{j_0}$. Then $\max_j|w_j|=1$ and $|s_k(w)|=\lambda^{-k}|s_k(z)|\le|s_k(z)|$. So $R_n'\le R_n$.
\end{proof}

For $s_1,\dots,s_K\in\C$ define the power series
\[
A(x)=\exp\Bigl(-\sum_{k=1}^K\frac{s_k}{k}x^k\Bigr)=\sum_{m\ge0}\alpha_mx^m,\qquad P_m=\alpha_0+\dots+\alpha_m ,
\]
so that $\sum_mP_mx^m=A(x)/(1-x)$.

The following lemma is based on the work of Biró \cite{Bir00} and Harcos \cite{Har}: the linearization is due to Biró, and the short proof below, via the inverse Newton--Girard formulae, follows Harcos.

\begin{lemma}\label{lem:harcos}
Let $n\ge2$, $\lfloor n/2\rfloor\le K<n$ and $s_1,\dots,s_K\in\C$. Put $D_n=\sum_{k=K+1}^n|P_{n-k}|/k$; note $D_n\ge1/n$, since $P_0=1$. Then there are $z_1=1,z_2,\dots,z_n\in\C$ with $s_k(z)=s_k$ for $k\le K$ and $|s_k(z)|=|P_n|/D_n$ for $K<k\le n$. Consequently
\[
R_n\le\max\Bigl(\max_{k\le K}|s_k|,\ \frac{|P_n|}{D_n}\Bigr).
\]
\end{lemma}

\begin{proof}
For $K<k\le n$ put $\sigma_k=\lambda u_k$, where $\lambda=P_n/D_n$ and $u_k=\overline{P_{n-k}}/|P_{n-k}|$ (or $u_k=1$ if $P_{n-k}=0$). Put $\sigma_k=s_k$ for $k\le K$. Then $\sum_{k=K+1}^n(\sigma_k/k)P_{n-k}=\lambda D_n=P_n$.

Let $W(x)=\sum_{m=0}^nw_mx^m$ be the truncation to degree $n$ of $\exp(-\sum_{k=1}^n\sigma_kx^k/k)$. Since $w_0=1$, the polynomial $x^nW(1/x)$ is monic of degree $n$; let $z_1,\dots,z_n$ be its roots, so that $W(x)=\prod_j(1-z_jx)$. Taking logarithms of power series with constant term $1$ gives $\sum_ks_k(z)x^k/k\equiv\sum_{k\le n}\sigma_kx^k/k\pmod{x^{n+1}}$, so $s_k(z)=\sigma_k$ for all $k\le n$.

Every product of two monomials $x^k,x^{k'}$ with $k,k'>K$ has degree at least $2K+2>n$. Hence, modulo $x^{n+1}$,
\[
\exp\Bigl(-\sum_{k\le n}\frac{\sigma_k}{k}x^k\Bigr)\equiv A(x)\Bigl(1-\sum_{k=K+1}^n\frac{\sigma_k}{k}x^k\Bigr),
\]
so $w_m=\alpha_m-\sum_{K<k\le m}(\sigma_k/k)\alpha_{m-k}$. Summing over $m\le n$ gives
\[
W(1)=P_n-\sum_{k=K+1}^n\frac{\sigma_k}{k}P_{n-k}=0 .
\]
So $1$ is one of the $z_j$, and we renumber so that $z_1=1$.
\end{proof}

Biró's construction \cite{Bir00} corresponds to Lemma~\ref{lem:harcos} with a constant first block $s_k=\gamma$, $|\gamma|=T$ (see \cite{Har}). With the parameter found by Harcos, the limit gives $\limsup R_n\le0.6936763\ldots<0.69368$ (see Remark~\ref{rem:harcos}).

\section{The limit theorem}\label{sec:limit}

\paragraph{The profile.} Fix $T\in(0,1)$, knots $0=u_0<u_1<\dots<u_m=\frac12$ and real numbers $\psi_0,\dots,\psi_m$. Let $\varphi:[0,\frac12]\to\R$ be the continuous piecewise-linear function with $\varphi(u_j)=\psi_j$, and let $\beta_j=(\psi_{j+1}-\psi_j)/(u_{j+1}-u_j)$ be its slopes. Put $g(u)=Te^{i\varphi(u)}$, $\gamma=g(0)$, $a=\Re\gamma$, and
\[
d(u)=\gamma-g(u)\quad(0<u\le\tfrac12),\qquad d(u)=\gamma\quad(\tfrac12<u\le1),\qquad d(0)=0,\qquad \kappa=\sup_{0<u\le1}|d(u)| .
\]
For $n\ge2$ we apply Lemma~\ref{lem:harcos} with $K=\lfloor n/2\rfloor$ and $s_k=g(k/n)$ for $1\le k\le K$ (note $k/n\le\frac12$). Since $|s_k|=T$,
\begin{equation}\label{eq:RnFn}
R_n\le\max(T,F_n),\qquad F_n=|P_n|/D_n .
\end{equation}

\begin{theoremA}
Assume $\kappa<1$ and $a\ge0$. (Then $a\le|\gamma|=T\le\kappa<1$, because $|d|=T$ on $(\frac12,1]$.)
\begin{enumerate}
\item The equation
\begin{equation}\label{eq:volterra}
t\rho(t)=d(t)+\int_0^td(u)\rho(t-u)\,du\qquad(0<t\le1)
\end{equation}
has exactly one bounded measurable solution $\rho$ on $(0,1]$.
\item Put
\[
p(t)=t^{-\gamma}+\int_0^t(t-v)^{-\gamma}\rho(v)\,dv,\qquad F=\frac{|p(1)|}{\int_0^{1/2}|p(t)|\,\frac{dt}{1-t}} .
\]
The denominator of $F$ is positive and finite, and $F_n\to F$ as $n\to\infty$.
\item Consequently $\limsup_nR_n\le\max(T,F)$.
\end{enumerate}
\end{theoremA}

Powers $t^w$ with $t>0$ and $w\in\C$ mean $e^{w\log t}$. Throughout the proof let $\Lambda=\max_j|\beta_j|$ and $\mu=\max(T\Lambda,2T)$. For $0<u\le\frac12$ we have $|d(u)|=T|1-e^{i(\varphi(u)-\varphi(0))}|\le T\Lambda u$, and for $u>\frac12$ we have $|d(u)|=T\le2Tu$. Hence
\begin{equation}\label{eq:dbound}
|d(u)|\le\mu u\quad\text{on }(0,1],\qquad |d|\le\kappa .
\end{equation}

\subsection*{Step 1: exact discrete identities}
Put $c_k=1-s_k$ for $k\le K$ and $c_k=1$ for $k>K$. Since $-\log(1-x)=\sum_kx^k/k$, we have $\sum_mP_mx^m=\exp(\sum_{k\ge1}c_kx^k/k)$. Write $c_k=(1-\gamma)+d_k$. Then $d_k=\gamma-g(k/n)=d(k/n)$ for $k\le K$, and $d_k=\gamma=d(k/n)$ for $K<k\le n$, because $k>K$ implies $k/n>\frac12$. Thus
\begin{equation}\label{eq:dk}
d_k=d(k/n)\qquad(1\le k\le n),
\end{equation}
and
\[
\sum_mP_mx^m=(1-x)^{\gamma-1}G(x),\qquad(1-x)^{\gamma-1}=\sum_{j\ge0}a_jx^j,\quad a_j=\frac{\Gamma(j+1-\gamma)}{\Gamma(1-\gamma)\,j!},
\]
where $G(x)=\exp(\sum_kd_kx^k/k)=\sum_m\delta_mx^m$. Here $\delta_0=1$ and $m\delta_m=\sum_{k=1}^md_k\delta_{m-k}$, from $xG'=(\sum_kd_kx^k)G$. Therefore
\begin{equation}\label{eq:Pj}
P_j=\sum_{i=0}^ja_{j-i}\delta_i .
\end{equation}

\subsection*{Step 2: the continuous problem}
Let $X$ be the Banach space of bounded Borel-measurable functions on $(0,1]$ with the sup norm, and $(\mathcal Kf)(t)=t^{-1}\int_0^td(u)f(t-u)\,du$. Then $\|\mathcal Kf\|\le\kappa\|f\|$, and $\mathcal Kf$ is continuous on $(0,1]$, being the convolution of two bounded functions divided by $t$. Equation \eqref{eq:volterra} reads $\rho=d(t)/t+\mathcal K\rho$, and $d(t)/t$ is bounded by \eqref{eq:dbound}. Since $\kappa<1$, the Neumann series gives a unique solution in $X$, and $\|\rho\|\le B:=\mu/(1-\kappa)$.

\emph{Regularity.} The function $d(t)/t$ is uniformly continuous on $(0,\frac12]$ (it tends to $-iT\beta_0e^{i\psi_0}$ as $t\to0$) and on $(\frac12,1]$. Also $|\mathcal K\rho(t)|\le\mu Bt/2$, and $\mathcal K\rho$ is continuous. Hence $\rho$ is uniformly continuous on $(0,\frac12]$ and on $(\frac12,1]$; it has a jump only at $\frac12$, and it is left-continuous there.

\emph{The function $p$.} The map $t\mapsto\int_0^tu^{-\gamma}\rho(t-u)\,du$ is continuous on $[0,1]$, being the convolution of $u^{-\gamma}\in L^1$ with a bounded function, so $p$ is continuous on $(0,1]$. Moreover $|p(t)|\ge t^{-a}-Bt^{1-a}/(1-a)>0$ for small $t$, and $|p(t)|\le t^{-a}+B/(1-a)$. So the denominator of $F$ is positive and finite.

\subsection*{Step 3: the discrete solution converges to $\rho$}
Let $\rho_n(m)=n\delta_m$ and $t_m=m/n$. By \eqref{eq:dk}, the recursion for $\delta_m$ reads
\begin{equation}\label{eq:discrete}
t_m\rho_n(m)=d(t_m)+\frac1n\sum_{k=1}^{m-1}d(t_k)\rho_n(m-k)\qquad(1\le m\le n).
\end{equation}
Since $|d(t_m)|\le\mu t_m$ and $\frac1n\sum_{k<m}|d(t_k)|\le\kappa t_m$, induction gives $|\rho_n(m)|\le\mu+\kappa B=B$.

Let $e_m=\rho_n(m)-\rho(t_m)$. Subtracting \eqref{eq:volterra} at $t=t_m$ from \eqref{eq:discrete},
\[
t_me_m=\frac1n\sum_{k=1}^{m-1}d(t_k)e_{m-k}+\tau_m,\qquad\tau_m=\frac1n\sum_{k=1}^{m-1}f_m(t_k)-\int_0^{t_m}f_m(u)\,du,
\]
where $f_m(u)=d(u)\rho(t_m-u)$. Hence $|e_m|\le\kappa\max_{l<m}|e_l|+|\tau_m|/t_m$, and so
\begin{equation}\label{eq:em}
\max_{m\le n}|e_m|\le\frac{\sup_m|\tau_m|/t_m}{1-\kappa}.
\end{equation}
Write $\tau_m=\sum_{k=1}^{m-1}\int_{t_{k-1}}^{t_k}(f_m(t_k)-f_m(u))\,du-\int_{t_{m-1}}^{t_m}f_m$. The last integral is at most $\mu Bt_m/n$ in modulus, by \eqref{eq:dbound}. The function $f_m$ is the product of $d$, which is continuous on $(0,\frac12]$ and on $(\frac12,1]$, and of $u\mapsto\rho(t_m-u)$, which has at most one jump. So at most two cells contain a discontinuity, and this happens only when $t_m>\frac12$; on these cells the oscillation of $f_m$ is at most $2\kappa B$. On every other cell the oscillation is at most $B\omega_d(1/n)+\kappa\omega_\rho(1/n)$, where $\omega_d,\omega_\rho$ are the moduli of uniform continuity of $d$ and $\rho$ on their two pieces. Dividing by $t_m$ (and using $t_m>\frac12$ when there are discontinuous cells),
\[
\sup_m\frac{|\tau_m|}{t_m}\le B\omega_d(1/n)+\kappa\omega_\rho(1/n)+\frac{\mu B+8\kappa B}{n}\longrightarrow0 .
\]
With \eqref{eq:em},
\begin{equation}\label{eq:rhoconv}
\max_{1\le m\le n}|\rho_n(m)-\rho(m/n)|\to0 .
\end{equation}

\subsection*{Step 4: asymptotics of $P_j$}
Put $\eta_l=\Gamma(1-\gamma)a_ll^\gamma=\Gamma(l+1-\gamma)l^\gamma/\Gamma(l+1)$ for $l\ge1$. Then $\eta_l\to1$, by the classical asymptotics of $\Gamma(l+\alpha)/\Gamma(l+\beta)$. Let $C_\eta=\sup_l|\eta_l|<\infty$, and put $\Pi_n(j)=\Gamma(1-\gamma)n^\gamma P_j$. By \eqref{eq:Pj},
\[
\Pi_n(j)=\eta_j\Bigl(\frac jn\Bigr)^{-\gamma}+\frac{\Gamma(1-\gamma)n^\gamma}{n}\rho_n(j)+\frac1n\sum_{l=1}^{j-1}\eta_l\Bigl(\frac ln\Bigr)^{-\gamma}\rho_n(j-l)\qquad(1\le j\le n).
\]
The middle term (the term $l=0$) has modulus at most $|\Gamma(1-\gamma)|Bn^{a-1}\to0$.

\emph{(B2) Domination.} Since $v^{-a}$ is non-increasing, $\frac1n\sum_{l=1}^{j-1}(l/n)^{-a}\le\int_0^{j/n}v^{-a}dv$. Hence, for $1\le j\le n$ and $t=j/n$,
\[
|\Pi_n(j)|\le Ct^{-a},\qquad C=C_\eta+|\Gamma(1-\gamma)|B+\frac{C_\eta B}{1-a}.
\]

\emph{(B1) Convergence.} For every $\eps>0$, $\sup_{\eps n\le j\le n}|\Pi_n(j)-p(j/n)|\to0$.

\begin{proof}[Proof of (B1)]
Let $t=j/n\in[\eps,1]$ and fix $\delta\in(0,\eps/2)$. Split $p(t)=t^{-\gamma}+I_{\le\delta}(t)+I_{>\delta}(t)$, where $I_{\le\delta}=\int_0^\delta u^{-\gamma}\rho(t-u)\,du$ and $I_{>\delta}=\int_\delta^tu^{-\gamma}\rho(t-u)\,du$. Split the last sum in $\Pi_n(j)$ in the same way, into $\Sigma_{\le\delta}$ ($1\le l\le\delta n$) and $\Sigma_{>\delta}$ ($\delta n<l\le j-1$).
\begin{enumerate}
\item $|\eta_j(j/n)^{-\gamma}-t^{-\gamma}|=|\eta_j-1|t^{-a}\le|\eta_j-1|\eps^{-a}\to0$ uniformly, since $j\ge\eps n$.
\item The middle term tends to $0$, as shown above.
\item $|\Sigma_{\le\delta}|\le C_\eta B\delta^{1-a}/(1-a)$ and $|I_{\le\delta}|\le B\delta^{1-a}/(1-a)\le C_\eta B\delta^{1-a}/(1-a)$; note $C_\eta\ge1$.
\item Let $\Sigma'$ be $\Sigma_{>\delta}$ with $\rho_n(j-l)$ replaced by $\rho((j-l)/n)$. Then, by \eqref{eq:rhoconv},
\[
|\Sigma_{>\delta}-\Sigma'|\le C_\eta\max_m|e_m|\cdot\frac1n\sum_{l\le n}\Bigl(\frac ln\Bigr)^{-a}\le\frac{C_\eta\max_m|e_m|}{1-a}\to0 .
\]
\item Let $\Sigma''$ be $\Sigma'$ with $\eta_l$ replaced by $1$. Then $|\Sigma'-\Sigma''|\le\sup_{l>\delta n}|\eta_l-1|\cdot B/(1-a)\to0$.
\item $\Sigma''=\frac1n\sum_{\delta n<l\le j-1}(l/n)^{-\gamma}\rho(t-l/n)$ is a right-endpoint Riemann sum, with cells of width $1/n$, for $I_{>\delta}$. Take $n\ge2/\delta$, so that every cell lies in $[\delta/2,1]$, where $|u^{-\gamma}|\le(\delta/2)^{-a}$. The two end cells contribute at most $2(\delta/2)^{-a}B/n$. On every other cell the oscillation of $u\mapsto u^{-\gamma}\rho(t-u)$ is at most $B\omega_1(1/n)+(\delta/2)^{-a}\omega_\rho(1/n)$, where $\omega_1$ is the modulus of continuity of $u^{-\gamma}$ on $[\delta/2,1]$, except on the at most one cell that contains the jump of $\rho(t-\cdot)$ (at $u=t-\frac12$); that cell contributes at most $2(\delta/2)^{-a}B/n$. Hence $|\Sigma''-I_{>\delta}|\to0$ uniformly in $t\in[\eps,1]$.
\end{enumerate}
Therefore $\limsup_n\sup_{\eps n\le j\le n}|\Pi_n(j)-p(j/n)|\le2C_\eta B\delta^{1-a}/(1-a)$ for every small $\delta>0$, and letting $\delta\to0$ proves (B1).
\end{proof}

\subsection*{Step 5: conclusion}
Since $|\Gamma(1-\gamma)n^\gamma|=|\Gamma(1-\gamma)|n^a$, \eqref{eq:RnFn} gives
\[
F_n=\frac{|\Pi_n(n)|}{\frac1n\sum_{j=0}^L|\Pi_n(j)|/(1-j/n)},\qquad L=n-K-1=\lceil n/2\rceil-1 .
\]
By (B1), $\Pi_n(n)\to p(1)$. In the denominator, the term $j=0$ equals $|\Gamma(1-\gamma)|n^{a-1}\to0$, and the terms $j\ge1$ equal $\int_0^{L/n}h_n(t)\,dt$, where $h_n(t)=|\Pi_n(\lceil nt\rceil)|/(1-\lceil nt\rceil/n)$. By (B1) and the continuity of $p$, $h_n(t)\to|p(t)|/(1-t)$ for every $t\in(0,\frac12)$. By (B2), $h_n(t)\le2Ct^{-a}$, which is integrable. Since $L/n\to\frac12$, dominated convergence shows that the denominator converges to $\int_0^{1/2}|p(t)|\,dt/(1-t)>0$. Hence $F_n\to F$, and \eqref{eq:RnFn} gives $\limsup R_n\le\max(T,F)$. This proves Theorem~A.\qed

\begin{remark}[The constant-phase case]\label{rem:harcos}
If $\varphi\equiv\psi_0$, then $d=0$ on $(0,\frac12]$, so $\rho=0$ there and $\rho(t)=\gamma/t$ on $(\frac12,1]$. With $w=-\gamma$,
\[
p(1)=1-w\int_0^{1/2}\frac{t^w}{1-t}\,dt,\qquad\int_0^{1/2}|p|\frac{dt}{1-t}=\int_0^{1/2}\frac{|t^w|}{1-t}\,dt .
\]
This is the limit formula of \cite{Har} for Biró's construction. For $w=-0.43246+0.54237i$, that is, $s_k=1-\alpha$ with the parameter $\alpha=0.56754+0.54237i$ found by Harcos (see the Addendum of \cite{Bir00}), it gives $F=0.6936763\ldots$, so $\max(T,F)<0.69368$. (The note \cite{Har} uses the complex conjugate $w=-0.43246-0.54237i$; conjugating the whole profile does not change $F$.)
\end{remark}

\begin{remark}\label{rem:knots}
The proof uses only that $\varphi$ is continuous and piecewise linear with finitely many pieces: this gives \eqref{eq:dbound}, the limit of $d(t)/t$ at $0$, and the uniform continuity of $d$ on $(0,\frac12]$. In particular it applies to any finite set of knots.
\end{remark}

\section{The certified ineq{}uality \texorpdfstring{$F<T$}{F<T}}\label{sec:cert}

\subsection{The profile}
We take $T=0.68637$, the $25$ equally spaced knots $u_j=j/48$ ($j=0,\dots,24$), and the phases $\psi_0,\dots,\psi_{24}$ of Table~\ref{tab:profile} in Appendix~\ref{app:profile}. They are exact decimal numbers, stored in the file \texttt{c42\_profile\_\allowbreak0.68637.json} of \cite{Bak26} (SHA-256 \texttt{dcea4edb\ldots ded395}). In ball arithmetic:
\begin{itemize}
\item $a=\Re\gamma=0.1660999\ldots\in(0,1)$;
\item $\max_j|\psi_j-\psi_0|=0.7753<\pi$, so on $(0,\frac12]$ the function $|d|=2T|\sin((\varphi-\psi_0)/2)|$ is largest at a knot, and $|d|\le0.5190$ there;
\item $|d|=T$ on $(\frac12,1]$, so $\kappa=T=0.68637<1$;
\item all slopes satisfy $1.20\le|\beta_j|\le5.82$.
\end{itemize}
So Theorem~A applies, and Theorem~\ref{thm:main} follows once we show $F<T$.

\subsection{An a posteriori bound}

\begin{lemma}\label{lem:apost}
Let $\tilde\rho$ be a bounded measurable function on $(0,1]$, and put
\[
R(t)=d(t)+\int_0^td(u)\tilde\rho(t-u)\,du-t\tilde\rho(t).
\]
If $\sup_t|R(t)/t|<\infty$, then $\|\rho-\tilde\rho\|_\infty\le\sup_{0<t\le1}|R(t)/t|/(1-\kappa)$.
\end{lemma}

\begin{proof}
The difference $e=\rho-\tilde\rho$ satisfies $e=\mathcal Ke+R/t$, so $\|e\|\le\kappa\|e\|+\|R/t\|$.
\end{proof}

Let $\tilde p(t)=t^{-\gamma}+\int_0^t(t-v)^{-\gamma}\tilde\rho(v)\,dv$ and $\eps=\|\rho-\tilde\rho\|_\infty$. Then $|p(t)-\tilde p(t)|\le\eps t^{1-a}/(1-a)$, and therefore, whenever the denominator below is positive,
\begin{equation}\label{eq:Fbound}
F\le\frac{|\tilde p(1)|+\eps/(1-a)}{\int_0^{1/2}|\tilde p|\frac{dt}{1-t}-\eps\int_0^{1/2}\frac{t^{1-a}}{(1-a)(1-t)}\,dt}.
\end{equation}

\subsection{The computation}
The program \texttt{rigorous\_limit.py} of \cite{Bak26} evaluates the right-hand side of \eqref{eq:Fbound} in Arb ball arithmetic \cite{Joh17} (through python-flint 0.9.0, at 192 bits), from the exact inputs.
\begin{itemize}
\item \emph{Grid and trial function.} Let $N=48M$ and $h=1/N$, so that all knots and $\frac12$ are grid points. The trial function $\tilde\rho$ is linear on each cell $[ih,(i+1)h]$, continuous except for a jump $J$ at $\frac12$ (where the true $\rho$ jumps). Its nodal values come from a floating-point collocation and are then rounded to exact binary numbers. This is the only floating-point step, and it is harmless: Lemma~\ref{lem:apost} holds for every $\tilde\rho$.
\item \emph{Nodal residuals.} On each cell $d$ is either $\gamma-Te^{i(\theta+\beta x)}$ or the constant $\gamma$, so its moments against the two hat functions have closed forms. Then $R(ih^\pm)$ is an exact discrete convolution, evaluated with Arb polynomial products.
\item \emph{Inside the cells.} With $\sigma_i$ the slope of $\tilde\rho$ on cell $i$ and $\Delta_k=\sigma_k-\sigma_{k-1}$,
\[
R''(t)=d''(t)+d'(t)\tilde\rho(0)+\sigma_0d(t)+\sum_{1\le k\le i}\Delta_kd(t-kh)+\mathbf 1_{i\ge N/2}Jd'(t-\tfrac12)-2\sigma_i
\]
inside cell $i$, and $|R'''|\le\Theta=T\Lambda^3+T\Lambda^2|\tilde\rho(0)|+T\Lambda(|\sigma_0|+\sum_k|\Delta_k|)+|J|T\Lambda^2$ with $\Lambda=\max_j|\beta_j|$ as in Section~\ref{sec:limit}. Linear interpolation with the Peano-kernel error bound (valid for complex-valued functions) then bounds $\sup|R/t|$ on each cell, using both one-sided values at $\frac12$. On the first cell we use $R(0)=0$ and $R'(0^+)=d'(0)-\tilde\rho(0)$.
\item \emph{Numerator and denominator.} $\tilde p(1)$ is computed exactly, cell by cell, from the moments of $u^{-\gamma}$ and $u^{1-\gamma}$. For the denominator we split $[0,\frac12]$ at $t_*\approx10^{-3}$. On $[0,t_*]$ we drop the weight, using $1/(1-t)\ge1$, and integrate exactly the lower bound $|\tilde p(t)|\ge t^{-a}-P_*t^{1-a}/(1-a)$, where $P_*$ bounds $|\tilde\rho|$ there. On each cell $[t_k,t_{k+1}]\subset[t_*,\frac12]$ let $L$ be the linear interpolant of $\tilde p$ at the end points. Then
\[
\int_{t_k}^{t_{k+1}}\frac{|\tilde p(t)|}{1-t}\,dt\ge\Bigl|\int_{t_k}^{t_{k+1}}\frac{L(t)}{1-t}\,dt\Bigr|-\frac{1}{1-t_{k+1}}\int_{t_k}^{t_{k+1}}|\tilde p-L|\,dt ,
\]
where the first integral (of $L$ itself, not of $|L|$) is in closed form, and $\int|\tilde p-L|\le\frac{h^2}8\int|\tilde p''|$, where
\[
\tilde p''(t)=\gamma(\gamma+1)t^{-\gamma-2}-\gamma\tilde\rho(0)t^{-\gamma-1}+\sigma_0t^{-\gamma}+\sum_{kh<t}\Delta_k(t-kh)^{-\gamma}\qquad(t<\tfrac12)
\]
is integrated term by term in modulus. Finally the $\eps$-term of \eqref{eq:Fbound} is subtracted, using
\[
\int_0^{1/2}\frac{t^{1-a}}{(1-a)(1-t)}\,dt\le\frac{2\cdot2^{a-2}}{(1-a)(2-a)} .
\]
\end{itemize}
The program prints PASS only if the lower bound for the denominator is certainly positive and the upper bound for $F$ is certainly smaller than $T$; all the hypotheses it uses ($0<a<1$, $|\psi_j-\psi_0|<3$, $\kappa<1$, the positivity on $[0,t_*]$, finiteness of all bounds, the exact format of the profile) are checked as well.

A second program, \texttt{independent\_check.py}, was written from the mathematical description only, without access to the first. It uses the same principle (Lemma~\ref{lem:apost} and \eqref{eq:Fbound}) but a different implementation: closed-form antiderivatives of a ``ramp'' representation of $\tilde\rho$, an interval enclosure of $R''$ on each cell instead of a global bound for $R'''$, and a smaller cut $t_*$. The results are in Table~\ref{tab:cert}.

\begin{table}[ht]
\centering
\caption{Certified bounds for the profile with $T=0.68637$. The bounds for $\sup|R/t|$ and $|p(1)|$ are rounded up and those for the denominator down; the last column is the quotient of the two printed bounds, rounded up. All four runs give $F<T$.}\label{tab:cert}
\medskip
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrcccc}
\toprule
program & $M$ & $N$ & $\sup|R/t|\le$ & $|p(1)|\le$ & $\int_0^{1/2}|p|\frac{dt}{1-t}\ge$ & $F\le$\\
\midrule
\texttt{rigorous\_limit.py} & 1280 & 61\,440 & $4.22\cdot10^{-7}$ & 0.39130280 & 0.57010586 & 0.68636867\\
\texttt{rigorous\_limit.py} & 2560 & 122\,880 & $1.06\cdot10^{-7}$ & 0.39130160 & 0.57010638 & 0.68636594\\
\texttt{independent\_check.py} & 1280 & 61\,440 & $4.22\cdot10^{-7}$ & 0.39130280 & 0.57010915 & 0.68636471\\
\texttt{independent\_check.py} & 2560 & 122\,880 & $1.06\cdot10^{-7}$ & 0.39130160 & 0.57011009 & 0.68636148\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Table~\ref{tab:cert}, $F<0.68637=T$ for the profile of Table~\ref{tab:profile}, and Theorem~A gives $\limsup R_n\le\max(T,F)=0.68637$.
\end{proof}

\paragraph{Cross-checks (floating point, not part of the proof).} A direct product-integration solver of the equation $tp(t)=\int_0^tc(u)p(t-u)\,du$, with $c=1-g$ on $[0,\frac12]$ and $c=1$ afterwards, gives $F=0.68636008$ for this profile, and reproduces $0.693676$ for a constant phase. The exact finite-$n$ construction \eqref{eq:RnFn} gives $F_n=0.6864165$, $0.6863783$ and $0.6863660$ for $n=2.5\cdot10^5$, $10^6$ and $4\cdot10^6$, approaching the same limit from above. Inside sampled cells, the true residual $|R/t|$, computed by adaptive quadrature, stays below the cell bounds of the checker.

\Needspace{12\baselineskip}
\section{Certified bounds for finite \texorpdfstring{$n$}{n}}\label{sec:finite}

\begin{theorem}\label{thm:finite}
For each $n$ in Table~\ref{tab:finite}, $R_n$ is at most the value given there.
\end{theorem}

\paragraph{Construction.} For each $n$ we apply Lemma~\ref{lem:harcos} with $K=n-\lfloor(n-1)/2\rfloor=\lfloor n/2\rfloor+1$ (one more than in Section~\ref{sec:limit}; Lemma~\ref{lem:harcos} allows both) and $s_k=ce^{i\varphi(k/n)}$, where $\varphi$ is piecewise linear with $24$ pieces and knots that are finer near $0$. The $26$ parameters are optimized numerically for each $n$, so that both halves end up with nearly the same modulus. This floating-point step only guides the search. The certified object is the polynomial $W(x)=(1-x)Q(x)$, where the coefficients $b_0=1,b_1,\dots,b_{n-1}$ of $Q$ are exact dyadic rationals (the midpoints of balls computed from the construction). The tuple consists of $z_1=1$, exactly because of the factor $1-x$, and the $n-1$ roots of $Z^{n-1}+b_1Z^{n-2}+\dots+b_{n-1}$. The roots are never computed: every power sum follows from the coefficients $w_i$ of $W$ through Newton's identities $s_k=-kw_k-\sum_{i=1}^{k-1}w_is_{k-i}$.

\paragraph{Certification.} Every $|s_k|$, $1\le k\le n$, is checked by at least two of three programs \cite{Bak26b}:
\begin{itemize}
\item[P] the generator, which computes $s_k=-k[x^k]\log W(x)$ in ball arithmetic at 320 bits;
\item[V] a separately written checker that reads only the certificate, checks $b_0=1$ and $W(1)=0$ exactly, and computes all $s_k$ in ball arithmetic either by Newton's identities or as the coefficients of $-xW'/W$, with its own power-series inverse;
\item[E] a checker in exact integer arithmetic (no floating point and no external library), which verifies $|s_k|\le r$ for every $k$ by comparing integers; it was run for $n\le5000$.
\end{itemize}
The values are rounded up to 12 decimals. So for $n\le5000$ every bound is confirmed by two programs written independently of the generator (V and E), and for $n\ge10\,000$ by one (V).

\begin{table}[ht]
\centering
\caption{Rigorous upper bounds for $R_n$ from explicit certified tuples.}\label{tab:finite}
\medskip
\begin{tabular}{rlc@{\qquad}rlc}
\toprule
$n$ & $R_n\le$ & checks & $n$ & $R_n\le$ & checks\\
\midrule
300 & 0.691018908239 & P V E & 20\,000 & 0.686540042277 & P V\\
500 & 0.689542310941 & P V E & 30\,000 & 0.686489957913 & P V\\
1\,000 & 0.688245154929 & P V E & 50\,000 & 0.686446081102 & P V\\
2\,000 & 0.687468053119 & P V E & 100\,000 & 0.686409189526 & P V\\
3\,000 & 0.687169029139 & P V E & 300\,000 & 0.686380380702 & P V\\
5\,000 & 0.686902345661 & P V E & 1\,000\,000 & 0.686368028005 & P V\\
10\,000 & 0.686673342516 & P V & & & \\
\bottomrule
\end{tabular}
\end{table}

For small $n$ we also certified, with checker E, tuples found by an unconstrained numerical search; they are stored as floating-point numbers, and their exact binary values are the certified tuples. For $n\le55$ they reproduce the values of Cheer and Goldston \cite{CG96} to 12 decimals, so they are not new. For larger $n$ they give $R_{70}\le0.699927441737$, $R_{100}\le0.696818594535$, $R_{150}\le0.694131485985$, $R_{200}\le0.692648924528$ and $R_{300}\le0.691018903643$. At $n=300$ the unconstrained search beats the construction above by only $4.6\cdot10^{-9}$, which suggests that the construction is close to optimal there.

Figure~\ref{fig:bounds} shows all these bounds. They do not by themselves bound $\limsup R_n$, since $R_n$ is not known to be monotone in $n$. They are consistent with Theorem~\ref{thm:main}: the values decrease steadily and stay above $0.68636$.

\begin{figure}[ht]
\centering
\includegraphics[width=0.94\textwidth]{fig_bounds.pdf}
\caption{Certified upper bounds for $R_n$: the smooth-phase construction (Table~\ref{tab:finite}, filled) and the unconstrained search (open; for $n\le55$ these reproduce Cheer and Goldston \cite{CG96}). Each point is a rigorous bound for one $n$; the horizontal lines are bounds for $\limsup R_n$. Left: all $n$, with the bound $0.69368$ of Biró and Harcos and Theorem~\ref{thm:main}. Right: $n\ge1000$, with the earlier claimed value $0.6873358063$ (Koshta \cite{Kos26}, unrefereed).}\label{fig:bounds}
\end{figure}

\section{Discussion}\label{sec:discussion}

\paragraph{The family of Theorem~A\@.} Minimizing $\max(T,F)$ over profiles in floating point, directly in the limit, gives about $0.6863655$ with $24$ equal pieces and about $0.686361$ with knots that are finer near $0$. Our certified value $0.68637$ is within $10^{-5}$ of the first. Pinho's certificate (Appendix~\ref{app:pinho}) reaches $0.6863607950$ with $49$ phases on the knots $j^2/4608$, so the second optimum is essentially attained. For his profile our floating-point solver gives $F\approx0.686360744$ (from $N=73\,728$, with convergence of order $h^2$), below his certified upper bounds $0.6863607743$ and $0.6863607774$. We also ran his main verifier on our profile: it reproduces our value of $\sup|R/t|$ and gives $F\le0.68636012$.

\paragraph{The gap.} The best lower bound for $\liminf R_n$ is still a constant slightly above $1/2$ \cite{Bir00b}, while all constructions so far give values near $0.686$. Natural questions are whether $\lim R_n$ exists, whether a different construction (for example, one not based on prescribing exactly half of the power sums) can go below the optimum of the family of Theorem~A, and whether Theorem~A can be made effective, that is, whether an explicit $n_0$ with $R_n\le0.68637$ for all $n\ge n_0$ can be given.

\paragraph{How the error is controlled.} The two programs of Section~\ref{sec:cert} are independent code, but they follow the same mathematical route, Lemma~\ref{lem:apost} and \eqref{eq:Fbound}. A mistake shared by these two statements would not be caught by running both; their proofs are short and given above.

\section*{Use of AI}
This work was carried out with substantial help from AI models, Claude Opus 5.5 and Claude Sonnet 5.5 (Anthropic). They were used for the literature search, for designing the constructions, for deriving and writing the proofs, for writing all of the code, and for drafting this text. The author planned and directed the work, ran all computations, and checked the results and the references. A separate instance of Claude reviewed the proof working only from the written note, and wrote the second checker of Section~\ref{sec:cert} without access to the first; its two reports are included in \cite{Bak26}. No professional mathematician has checked the arguments yet. Corrections are very welcome. Appendix~\ref{app:pinho} was written by R.~Pinho; its last paragraph states how it was prepared and checked.

\section*{Data and code}
The proof of Theorem~\ref{thm:main}, the profile and both checkers are in \cite{Bak26} (version 1.1.0). The finite-$n$ certificates and their three checkers are in \cite{Bak26b}. Both are archived on Zenodo; the archive of \cite{Bak26b} also contains the large certificates ($n\ge30\,000$, up to 218 MB). The certificate and the verifiers of Appendix~\ref{app:pinho} are in \cite{Pin26b}.

\section*{Acknowledgements}
I thank András Biró and Gergely Harcos for reading the first two sections and for their comments on the history of the linearization. I thank Ricardo Pinho for reading the code of \cite{Bak26} carefully, for reporting a bug in the first checker of its version 1.0.0 (a missing positivity check of the denominator bound, which did not affect the result), for sharing his certificate and verifiers, and for writing Appendix~\ref{app:pinho}.

{\raggedright

}

\appendix
\section{The profile}\label{app:profile}
\begin{table}[ht]
\centering
\caption{The phases $\psi_j=\varphi(j/48)$ of the profile with $T=0.68637$ (exact decimals).}\label{tab:profile}
\medskip\footnotesize
\begin{tabular}{rl@{\quad}rl@{\quad}rl@{\quad}rl}
\toprule
$j$ & $\psi_j$ & $j$ & $\psi_j$ & $j$ & $\psi_j$ & $j$ & $\psi_j$\\
\midrule
0 & $-1.3263721970070639$ & 7 & $-1.0038358555840339$ & 14 & $-0.8261837095643588$ & 21 & $-0.6403292454488249$\\
1 & $-1.2051941729697693$ & 8 & $-0.9775022685808040$ & 15 & $-0.8008543873844631$ & 22 & $-0.6114334756718721$\\
2 & $-1.1646625011528973$ & 9 & $-0.9517710586610195$ & 16 & $-0.7752453919165897$ & 23 & $-0.5816917056214177$\\
3 & $-1.1231259930522046$ & 10 & $-0.9264376558164993$ & 17 & $-0.7492783897382005$ & 24 & $-0.5510810493931545$\\
4 & $-1.0903014648736054$ & 11 & $-0.9013360493727731$ & 18 & $-0.7228792439055676$ &  & \\
5 & $-1.0595822516417037$ & 12 & $-0.8763320557453986$ & 19 & $-0.6959729461692964$ &  & \\
6 & $-1.0310889220729844$ & 13 & $-0.8513131401702352$ & 20 & $-0.6684830921710266$ &  & \\
\bottomrule
\end{tabular}
\end{table}

\section{A certificate with \texorpdfstring{$C_{42}\le0.6863607950$}{C42 <= 0.6863607950}, by Ricardo Pinho}\label{app:pinho}

We apply the main paper's Theorem~A, based on the Bir\'o--Harcos linearization,
with the notation \(T,\psi_j,\varphi,\gamma,a,d,\rho,p,F,\kappa\)
used there. The certificate \texttt{C42\_compact\_best.json} specifies
\(49\) exact rational phases \(\psi_j\) at
\[
 u_j=\frac{j^2}{4608}\quad(0\le j\le48),\qquad
 T=0.6863607950=\frac{137272159}{200000000}.
\]
The decimal strings in that file are exact, not floating-point inputs.
Its SHA-256 digest is
\begin{center}\small\ttfamily
ac8d052d567069c6f2b32583791515628fde0fdfe3a1c15e8b2967d45e898765
\end{center}
Interpolate the phases linearly, put \(\gamma=Te^{i\psi_0}\),
\(a=\operatorname{Re}\gamma\), and retain the paper's definition
\(d(u)=\gamma-Te^{i\varphi(u)}\) for \(0<u\le1/2\),
\(d(u)=\gamma\) for \(u>1/2\), with \(d(0)=0\).
Here \(-\pi/2<\psi_0<0\), so \(a>0\); linear interpolation gives
\[
 \sup_{0\le u\le1/2}|\varphi(u)-\psi_0|
 =0.8560993691766869<1.
\]
Thus \(|d(u)|\le T|\varphi(u)-\psi_0|<T\) on the first half,
using \(|1-e^{ix}|\le|x|\), and \(\kappa=T<1\) since
\(|d|=T\) on the second half. Theorem~A applies to these unequally spaced
knots: by Remark~\ref{rem:knots} of the main paper its proof works for any finite set
of knots. Here there are \(48\) linear pieces with a finite largest
absolute slope \(\Lambda\), giving \(|d(u)|\le T\Lambda u\) near zero.
Theorem~A concludes \(\limsup_nR_n\le\max(T,F)\) for the exact limit
ratio
\[
 F=\frac{|p(1)|}{\int_0^{1/2}|p(t)|\,dt/(1-t)},\qquad
 p(t)=t^{-\gamma}+\int_0^t(t-v)^{-\gamma}\rho(v)\,dv,
\]
with \(\rho\) the unique bounded solution of its Volterra
equation \(t\rho(t)=d(t)+\int_0^td(u)\rho(t-u)\,du\). So any certified upper bound on \(F\) that is below \(T\)
gives \(C_{42}\le T\).

We give the two error estimates used to sharpen the paper's a posteriori
bound (Lemma~\ref{lem:apost} and bound~\eqref{eq:Fbound}). Write \(H=1/2\), \(b_r=1-a>0\),
and \(\operatorname{Beta}(x,y)=\int_0^1 s^{x-1}(1-s)^{y-1}\,ds\).
For a bounded measurable trial \(\widetilde\rho\), define
\[
 R(t)=d(t)+\int_0^t d(u)\widetilde\rho(t-u)\,du
       -t\widetilde\rho(t),\qquad
 \widetilde p(t)=t^{-\gamma}+\int_0^t(t-v)^{-\gamma}
                                      \widetilde\rho(v)\,dv.
\]
Let \(r\) be a bounded nonnegative measurable majorant of \(|R(t)/t|\),
and set \(e(t)=|\rho(t)-\widetilde\rho(t)|\),
\(E(t)=\int_0^t e(v)\,dv\). Values at isolated jumps do not affect these
integrals. In the computation, \(r\) is constant on each grid cell.

\begin{lemma}[Integrated residual]\label{lem:B1}
Put \(\mathcal A_x=\int_0^x r(v)v^{-T}\,dv\) and
\(S_x=\int_0^x r(v)\,dv\). Then
\[
 E(t)\le t^T \mathcal A_t,\qquad e(t)\le r(t)+Tt^{T-1}\mathcal A_t
 \quad\hbox{almost everywhere}.
\]
The numerator error \(|p(1)-\widetilde p(1)|\) is at most
\[
 \mathcal E_N=\int_0^1 r(v)(1-v)^{-a}\,dv
                  +T \mathcal A_1\operatorname{Beta}(T,b_r),
\]
and the denominator error
\(\left|\int_0^H(|p(t)|-|\widetilde p(t)|)\,dt/(1-t)\right|\)
is at most
\[
 \mathcal E_D=\frac{2}{b_r}\left[H^{b_r} S_H+
                T \mathcal A_H H^{T+b_r}\operatorname{Beta}(T,b_r+1)\right].
\]
\end{lemma}

\begin{proof}
Subtracting the trial equation from the Volterra equation and taking
absolute values, with \(|d|\le T\), gives
\(e(t)\le r(t)+TE(t)/t\). Consequently
\((t^{-T}E(t))'\le t^{-T}r(t)\) almost everywhere.
Integrate from \(\varepsilon\) to \(t\) and let
\(\varepsilon\downarrow0\): \(\rho\) is bounded by Theorem~A and
\(\widetilde\rho\) by assumption, so \(e\) is bounded and
\(\varepsilon^{-T}E(\varepsilon)=O(\varepsilon^{1-T})\to0\).
This proves both assertions about \(E,e\).
The triangle inequality in the definition of \(p\) gives
\[
 |p(t)-\widetilde p(t)|\le\int_0^t(t-v)^{-a}e(v)\,dv.
\]
At \(t=1\), insert the bound on \(e\), use \(\mathcal A_v\le \mathcal A_1\),
and evaluate \(\int_0^1v^{T-1}(1-v)^{-a}\,dv=\operatorname{Beta}(T,b_r)\).
This proves the numerator estimate. The reverse triangle inequality,
\(1/(1-t)\le2\) for \(t\le H\), and Tonelli's theorem for the
nonnegative integrand give a denominator error at most
\[
 2\int_0^H\int_0^t(t-v)^{-a}e(v)\,dv\,dt
 =\frac{2}{b_r}\int_0^H e(v)(H-v)^{b_r}\,dv.
\]
Insert the bound on \(e\), bound \((H-v)^{b_r}\le H^{b_r}\) in its
\(r\)-term and \(\mathcal A_v\le \mathcal A_H\) in its other term, and substitute
\(v=Hs\) to evaluate the latter integral as
\(H^{T+b_r}\operatorname{Beta}(T,b_r+1)\). All endpoint integrals converge because
\(0<T<1\) and \(0\le a<1\).
\end{proof}

\begin{lemma}[A smaller kernel cap near zero]\label{lem:B2}
Suppose \(0<\delta\le H\) and
\(\sup_{0\le u\le\delta}|d(u)|\le k_\delta\le T\), with
\(k_\delta\ge0\). Define
\[
 U_\delta=\delta^{k_\delta}\int_0^\delta r(v)v^{-k_\delta}\,dv,
 \qquad \mathcal Q_x=\delta^{-T}U_\delta+\int_\delta^x r(v)v^{-T}\,dv
 \quad(x\ge\delta).
\]
Then \(E(\delta)\le U_\delta\), \(E(t)\le t^T\mathcal Q_t\) for
\(t\ge\delta\), and valid replacements for the preceding errors are
\begin{align*}
 \mathcal E_{N,\delta}
 &= (1-\delta)^{-a}U_\delta
       +\int_\delta^1r(v)(1-v)^{-a}\,dv+T \mathcal Q_1\operatorname{Beta}(T,b_r),\\
 \mathcal E_{D,\delta}
 &=\frac{2}{b_r}\left[H^{b_r}\left(U_\delta+\int_\delta^H r(v)\,dv\right)
             +T \mathcal Q_H H^{T+b_r}\operatorname{Beta}(T,b_r+1)\right].
\end{align*}
\end{lemma}

\begin{proof}
For \(t\le\delta\), every argument of \(d\) in the residual equation
lies in \([0,\delta]\), so \(e\le r+k_\delta E/t\).
The integrating-factor argument of Lemma~\ref{lem:B1}, now with
\(k_\delta<1\), gives \(E(\delta)\le U_\delta\); it also works
when \(k_\delta=0\). For \(t\ge\delta\), use the global cap again
and integrate \((t^{-T}E)'\le t^{-T}r\) from \(\delta\).
Replacing \(E(\delta)\) by \(U_\delta\) gives \(E(t)\le t^T\mathcal Q_t\),
and hence \(e(t)\le r(t)+Tt^{T-1}\mathcal Q_t\) almost everywhere there.

Split the numerator error integral of Lemma~\ref{lem:B1} at \(\delta\).
On the early part, \((1-v)^{-a}\le(1-\delta)^{-a}\), so its
contribution is at most \((1-\delta)^{-a}U_\delta\).
On the late part insert the new bound on \(e\), use \(\mathcal Q_v\le \mathcal Q_1\),
and enlarge the nonnegative beta integral from \([\delta,1]\)
to \([0,1]\). For the denominator use the same Tonelli estimate
\((2/b_r)\int_0^H e(v)(H-v)^{b_r}\,dv\).
Its early part is at most \((2/b_r)H^{b_r} U_\delta\).
On the late part, bound \((H-v)^{b_r}\le H^{b_r}\) in the \(r\)-term,
use \(\mathcal Q_v\le \mathcal Q_H\) in the other term, and enlarge that nonnegative
integral to \([0,H]\). The beta evaluation in Lemma~\ref{lem:B1} proves the
formula. All integrals converge since \(k_\delta\le T<1\) and
\(a<1\).
\end{proof}

For these phases one may take
\(k_\delta=T\sup_{0\le u\le\delta}|\varphi(u)-\psi_0|\): the
exponential inequality used above proves the cap, and a linear phase
attains its largest absolute excursion at a knot or the cutoff.
The verifiers use \(\delta=1/256,1/64,1/16\).
One may take the minimum of the valid numerator error bounds, and
separately the minimum of the valid denominator error bounds, including
those from Lemma~\ref{lem:apost}. If \(\mathcal P_0\) is a certified upper bound for \(|\widetilde p(1)|\)
and \(\mathcal D_0\) a certified lower bound for
\(\int_0^H|\widetilde p(t)|\,dt/(1-t)\), then
\[
 F\le\frac{\mathcal P_0+\mathcal E_N}{\mathcal D_0-\mathcal E_D}
 \quad\text{provided }\mathcal D_0-\mathcal E_D>0,
\]
by the triangle and reverse triangle inequalities; the same statement
holds for any of the valid choices of errors above.

The two supplied PASS receipts use \(N=14155776=4608\cdot3072\)
uniform cells on \([0,1]\), so every phase knot and \(H\) is a grid
point. The primary verifier uses \(224\)-bit Arb ball arithmetic;
the adapted Bakeas verifier uses \(192\) bits. Exact rational comparisons
of their recorded upper bounds give, respectively,
\[
 F\le0.6863607742194886,\qquad F\le0.6863607773202807.
\]
These are upward-rounded displays of the receipts' rational bounds.
Both bounds are strictly below \(T\),
so Theorem~A gives \(C_{42}=\limsup_nR_n\le T\).
The verifiers are separate implementations, one adapted from Bakeas's
\texttt{independent\_check.py}, but share Lemmas~\ref{lem:B1} and~\ref{lem:B2}:
a mistake in these bounds would not be caught by running both.

Lemma~\ref{lem:B2} carries the result. With the primary receipt's numbers at this
grid, the sup-norm bound~\eqref{eq:Fbound} gives \(F\approx0.6863934\),
Lemma~\ref{lem:B1} alone gives \(F\approx0.6863610530\), and Lemma~\ref{lem:B2} with
\(\delta=1/256\) gives \(F\approx0.6863608171\), all above \(T\).
Only \(\delta=1/64\) (\(F\approx0.6863607838\)) and \(\delta=1/16\)
certify \(F<T\), with a margin \(T-F\approx2.08\times10^{-8}\) for
\(\delta=1/16\). The local cap matters because the residual bound is
largest near zero (worst cell at the first knot \(t=1/4608\)), where
the global cap \(T\) overstates the kernel.

This result is unrefereed. It was found and checked by AI agents under
Ricardo Pinho's direction, and reviewed by AI, and by the author of the
main paper with AI assistance, not by an independent human referee. The code, certificate,
derivation, and receipts are available at commit \texttt{2f49f2f0} of the
certificate repository:
\begin{center}\small
\url{https://github.com/rpinho/math-certificates/tree/2f49f2f05105d89515c969706600e05b88ae05cf/c42/volterra-quadratic-knots}
\end{center}


\begin{thebibliography}{99}
\bibitem{Atk61} F.\,V. Atkinson, \emph{On sums of powers of complex numbers}, Acta Math. Acad. Sci. Hungar. \textbf{12} (1961), 185--188.
\bibitem{Atk69} F.\,V. Atkinson, \emph{Some further estimates concerning sums of powers of complex numbers}, Acta Math. Acad. Sci. Hungar. \textbf{20} (1969), 193--210.
\bibitem{Bak26} V. Bakeas, \emph{Turán's pure power sum constant: $C_{42}\le0.68637$}, version 1.1.0 (2026), \url{https://github.com/Bakeas/turan-c42-bound}, \href{https://doi.org/10.5281/zenodo.23836302}{doi:10.5281/zenodo.23836302}.
\bibitem{Bak26b} V. Bakeas, \emph{Certified upper bounds in Turán's pure power sum problem (Erdős \#519): certificates and checkers}, version 1.0.0 (2026), \url{https://github.com/Bakeas/turan-power-sum-certificates}, \href{https://doi.org/10.5281/zenodo.23806909}{doi:10.5281/zenodo.23806909}.
\bibitem{Bir94} A. Biró, \emph{On a problem of Turán concerning sums of powers of complex numbers}, Acta Math. Hungar. \textbf{65} (1994), 209--216.
\bibitem{Bir00b} A. Biró, \emph{An improved estimate in a power sum problem of Turán}, Indag. Math. (N.S.) \textbf{11} (2000), 343--358.
\bibitem{Bir00} A. Biró, \emph{An upper estimate in Turán's pure power sum problem}, Indag. Math. (N.S.) \textbf{11} (2000), 499--508.
\bibitem{CG96} A.\,Y. Cheer and D.\,A. Goldston, \emph{Turán's pure power sum problem}, Math. Comp. \textbf{65} (1996), 1349--1358.
\bibitem{EP519} T. Bloom, \emph{Erdős problem \#519}, \url{https://www.erdosproblems.com/519}.
\bibitem{Gri26} S. Griego, \emph{An improved asymptotic certificate for Turán's pure power sum constant $C_{42}$}, version 1.0.0 (2026), \url{https://github.com/sebastian-griego/turan-c42-certificate}.
\bibitem{Har} G. Harcos, \emph{On a result of András Biró}, unpublished manuscript (2000), \url{https://www.renyi.hu/~gharcos/biro.pdf}.
\bibitem{KSS64} J. Komlós, A. Sárközy and E. Szemerédi, \emph{On sums of powers of complex numbers} (in Hungarian), Mat. Lapok \textbf{15} (1964), 337--347.
\bibitem{Joh17} F. Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}, IEEE Trans. Comput. \textbf{66} (2017), 1281--1292.
\bibitem{Kos26} D. Koshta, \emph{Lowering the first-block cut-off in the coefficient-cancellation bound for Turán's pure power-sum constant}, unrefereed note (2026), \url{https://github.com/DennisKoshta/c42-turan-power-sum-certificate}.
\bibitem{Pin26} R. Pinho, \emph{A 256-step certificate for Turán's pure power-sum constant}, unrefereed, Hexagon preprint \href{https://hexagonmath.org/2610.00485v1}{hexagon:2610.00485v1} (2026); code at \url{https://github.com/rpinho/c42-certificate/tree/a8a9bc309bd1992413fa07595bd60c5e3fa1b65b}.
\bibitem{Pin26b} R. Pinho, \emph{Certificate for $C_{42}\le0.6863607950$ on Bakeas's Theorem A}, unrefereed (2026), \url{https://github.com/rpinho/math-certificates/tree/2f49f2f05105d89515c969706600e05b88ae05cf/c42/volterra-quadratic-knots}; Optimization Constants repository, \href{https://github.com/teorth/optimizationproblems/pull/305}{pull request \#305}.
\bibitem{TaoOC} T. Tao et al., \emph{Optimization constants repository}, crowdsourced, constant C42, \url{https://github.com/teorth/optimizationproblems}.
\bibitem{Tur84} P. Turán, \emph{On a New Method of Analysis and its Applications}, Wiley, New York, 1984.
\end{thebibliography}
\end{document}